\documentclass[11pt]{article}
\usepackage[margin=2.5cm]{geometry}
\pdfinfoomitdate=1\pdftrailerid{}
\usepackage{amsmath,amsthm,amssymb,booktabs,graphicx,hyperref}
\usepackage[T1]{fontenc}
\newtheorem{theorem}{Theorem}
\newtheorem{definition}{Definition}
\title{All 92 Johnson solids have Hamiltonian unfoldings}
\author{Ra\'ul de la Fuente Torralba\\ \small Independent Researcher, Madrid, Spain\\ \small \texttt{rauldvp@gmail.com} \quad ORCID: \href{https://orcid.org/0009-0009-7924-2339}{0009-0009-7924-2339}}
\date{December 2026}
\begin{document}
\maketitle
\begin{abstract}
A Hamiltonian (or zipper) unfolding of a convex polyhedron cuts its surface along a Hamiltonian path of its edges and unfolds it into a single non-overlapping planar polygon, so that the polyhedron could be closed with a single zipper. Demaine, Demaine, Lubiw, Shallit and Shallit showed that all Platonic and Archimedean solids admit such unfoldings. We show, by a computer search with independent verification, that all 92 Johnson solids admit a Hamiltonian unfolding whose boundary is a simple polygon. All cut paths and drawings of the 92 nets are provided.
\end{abstract}

\section{Introduction}
An \emph{edge unfolding} of a convex polyhedron $P$ cuts the surface of $P$ along a spanning tree of its edges and develops it into the plane; it is valid if the resulting polygon does not overlap itself. Whether every convex polyhedron has a valid edge unfolding is a long-standing open problem (see \cite{DO07,Ueh20}). Shephard \cite{She75} introduced the restriction in which the cut tree is a path, i.e.\ a Hamiltonian path of the 1-skeleton; following \cite{DDLSS10} we call these \emph{Hamiltonian} or \emph{zipper} unfoldings, since the polyhedron can then be closed with a single zipper.

Demaine et al.\ \cite{DDLSS10} showed that all Platonic and Archimedean solids have Hamiltonian unfoldings, and observed that the rhombic dodecahedron has none because its graph has no Hamiltonian path. Demaine, Demaine and Uehara \cite{DDU13} found domes whose graphs are Hamiltonian but which have no Hamiltonian unfolding. The Johnson solids \cite{Joh66} are the 92 strictly convex polyhedra with regular faces that are not uniform. Their edge unfoldings have been studied in other contexts, for example to find common unfoldings with the regular tetrahedron \cite{AHU16}. To our knowledge, their Hamiltonian unfoldability has not been settled before.

\begin{definition}
A \emph{Hamiltonian unfolding} of a convex polyhedron $P$ is an edge unfolding whose cut edges form a Hamiltonian path of the graph of $P$ and whose faces have pairwise disjoint interiors. It is \emph{strict} if, in addition, its boundary is a simple polygon.
\end{definition}

\section{Result}
\begin{theorem}\label{thm:ham}
Every one of the 92 Johnson solids $J_1,\dots,J_{92}$ admits a strict Hamiltonian unfolding.
\end{theorem}

The proof is computational: for each solid we exhibit a Hamiltonian cut path and verify that the resulting unfolding is strict. Every cut path is listed in the accompanying data, so the theorem can be checked solid by solid. Figure~\ref{fig} shows three examples, Table~\ref{tab} lists the sizes of the solids, and the appendix shows all 92 nets.

\begin{figure}[t]\centering
\includegraphics[width=\textwidth]{fig_nets.pdf}
\caption{Strict Hamiltonian unfoldings of $J_{17}$, $J_{63}$ and $J_{92}$. The cut path (zipper) is drawn as the dark boundary, and its two ends are marked with red dots. Triangles, squares, pentagons, hexagons, octagons and decagons are coloured yellow, blue, green, pink, purple and orange.}\label{fig}
\end{figure}

\section{Method}
\paragraph{Data.} Vertex coordinates of the Johnson solids were taken from the public data of the \texttt{coxeter} Python package \cite{coxeter}. For each solid the faces were recovered as the coplanar facets of the convex hull, and we checked that all edges have equal length, every face is a regular polygon, and $V-E+F=2$.

\paragraph{Search.} We run a depth-first search over Hamiltonian paths with two prunings. (i) The unvisited vertices must remain connected to the current end of the path. (ii) Geometric pruning: an edge between two visited vertices that are not consecutive on the path can never be cut, so it is a definite hinge; faces joined by definite hinges have a fixed relative position, and if two faces in such a rigid block overlap, no completion can be valid. For the larger solids the search was run with random restarts. Overlap of two faces is tested with the separating-axis theorem for convex polygons, with tolerance $10^{-7}$.

\paragraph{Validation and verification.} The code was first validated on known cases: all 72 Hamiltonian paths of the cube give valid unfoldings; the rhombic dodecahedron is reported to have none; all Platonic and Archimedean solids are found to have Hamiltonian unfoldings, in agreement with \cite{DDLSS10}. Every unfolding reported here was then recomputed by an independent routine without any pruning, which checks that the cut is a Hamiltonian path along edges of the solid, that no two faces overlap, and that the boundary is a simple polygon (no two boundary segments meet except at shared endpoints).

\begin{table}[t]\centering\footnotesize
\begin{tabular}[t]{rrrr}\toprule $n$ & $V$ & $E$ & $F$\\\midrule
1 & 5 & 8 & 5\\
2 & 6 & 10 & 6\\
3 & 9 & 15 & 8\\
4 & 12 & 20 & 10\\
5 & 15 & 25 & 12\\
6 & 20 & 35 & 17\\
7 & 7 & 12 & 7\\
8 & 9 & 16 & 9\\
9 & 11 & 20 & 11\\
10 & 9 & 20 & 13\\
11 & 11 & 25 & 16\\
12 & 5 & 9 & 6\\
13 & 7 & 15 & 10\\
14 & 8 & 15 & 9\\
15 & 10 & 20 & 12\\
16 & 12 & 25 & 15\\
17 & 10 & 24 & 16\\
18 & 15 & 27 & 14\\
19 & 20 & 36 & 18\\
20 & 25 & 45 & 22\\
21 & 30 & 55 & 27\\
22 & 15 & 33 & 20\\
23 & 20 & 44 & 26\\
24 & 25 & 55 & 32\\
25 & 30 & 65 & 37\\
26 & 8 & 14 & 8\\
27 & 12 & 24 & 14\\
28 & 16 & 32 & 18\\
29 & 16 & 32 & 18\\
30 & 20 & 40 & 22\\
31 & 20 & 40 & 22\\
\bottomrule\end{tabular}\hfill\begin{tabular}[t]{rrrr}\toprule $n$ & $V$ & $E$ & $F$\\\midrule
32 & 25 & 50 & 27\\
33 & 25 & 50 & 27\\
34 & 30 & 60 & 32\\
35 & 18 & 36 & 20\\
36 & 18 & 36 & 20\\
37 & 24 & 48 & 26\\
38 & 30 & 60 & 32\\
39 & 30 & 60 & 32\\
40 & 35 & 70 & 37\\
41 & 35 & 70 & 37\\
42 & 40 & 80 & 42\\
43 & 40 & 80 & 42\\
44 & 18 & 42 & 26\\
45 & 24 & 56 & 34\\
46 & 30 & 70 & 42\\
47 & 35 & 80 & 47\\
48 & 40 & 90 & 52\\
49 & 7 & 13 & 8\\
50 & 8 & 17 & 11\\
51 & 9 & 21 & 14\\
52 & 11 & 19 & 10\\
53 & 12 & 23 & 13\\
54 & 13 & 22 & 11\\
55 & 14 & 26 & 14\\
56 & 14 & 26 & 14\\
57 & 15 & 30 & 17\\
58 & 21 & 35 & 16\\
59 & 22 & 40 & 20\\
60 & 22 & 40 & 20\\
61 & 23 & 45 & 24\\
62 & 10 & 20 & 12\\
\bottomrule\end{tabular}\hfill\begin{tabular}[t]{rrrr}\toprule $n$ & $V$ & $E$ & $F$\\\midrule
63 & 9 & 15 & 8\\
64 & 10 & 18 & 10\\
65 & 15 & 27 & 14\\
66 & 28 & 48 & 22\\
67 & 32 & 60 & 30\\
68 & 65 & 105 & 42\\
69 & 70 & 120 & 52\\
70 & 70 & 120 & 52\\
71 & 75 & 135 & 62\\
72 & 60 & 120 & 62\\
73 & 60 & 120 & 62\\
74 & 60 & 120 & 62\\
75 & 60 & 120 & 62\\
76 & 55 & 105 & 52\\
77 & 55 & 105 & 52\\
78 & 55 & 105 & 52\\
79 & 55 & 105 & 52\\
80 & 50 & 90 & 42\\
81 & 50 & 90 & 42\\
82 & 50 & 90 & 42\\
83 & 45 & 75 & 32\\
84 & 8 & 18 & 12\\
85 & 16 & 40 & 26\\
86 & 10 & 22 & 14\\
87 & 11 & 26 & 17\\
88 & 12 & 28 & 18\\
89 & 14 & 33 & 21\\
90 & 16 & 38 & 24\\
91 & 14 & 26 & 14\\
92 & 18 & 36 & 20\\
\bottomrule\end{tabular}
\caption{Johnson solid $J_n$ and its numbers of vertices $V$, edges $E$ and faces $F$. All 92 admit a strict Hamiltonian unfolding.}\label{tab}
\end{table}

\section{Further questions}
Natural next steps are to determine which Johnson solids admit \emph{doubly} Hamiltonian unfoldings, in which the faces also form a chain \cite{DDLSS10}, to settle the same questions for other families such as the Catalan solids, and to count Hamiltonian unfoldings up to symmetry, as was done for the cube \cite{DDLSS10,ORo10}.

\paragraph{Data availability.} The cut paths, coordinates, drawings of all 92 nets, search code and verification script are openly available on Zenodo, \url{https://doi.org/10.5281/zenodo.24948646}.

\paragraph{Acknowledgements.} I thank Joseph O'Rourke and Ryuhei Uehara for their kind encouragement and advice.

\clearpage
\appendix
\section{The 92 nets}
In each net the cut path is the dark boundary and its two ends are marked with red dots.
\begin{center}
\includegraphics[height=0.85\textheight]{nets_1.pdf}
\end{center}
\clearpage
\begin{center}\includegraphics[height=0.92\textheight]{nets_2.pdf}\end{center}
\clearpage
\begin{center}\includegraphics[height=0.92\textheight]{nets_3.pdf}\end{center}
\clearpage
\begin{center}\includegraphics[width=\textwidth]{nets_4.pdf}\end{center}
\end{document}